\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=.94in,vmargin=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A 36-cell counterexample to flip connectivity for stone-and-bone tilings},pdfauthor={Xu Chenshuo},pdfsubject={Tiling reconfiguration and Propp's Problem 19}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\reg}{\mathcal R}
\newcommand{\tiles}{\mathcal T}
\newcommand{\spos}{S_+}
\newcommand{\sneg}{S_-}
\begin{document}
\begin{center}
{\LARGE\bfseries A 36-cell counterexample to flip connectivity\\[.12em]
for stone-and-bone tilings\par}\vspace{.7em}
{\large Xu Chenshuo}
\end{center}
\begin{abstract}
Propp asked whether two-tile flips connect the stone-and-bone tilings of every finite simply connected region of the hexagonal grid. We exhibit a region of 36 cells with exactly two tilings. Reflection exchanges them, and a local check using their threefold rotational symmetry shows that neither has a first flip. An independent enumeration gives the stronger conclusion that a move must replace all twelve tiles to pass between the tilings. We describe the search that produced the example, its unsuccessful tests, and a limitation of a possible shortcut: all 112 legal tile placements occur with positive weight in a fractional tiling, although only 24 occur in actual tilings.
\end{abstract}

\section{The example}
A \emph{bone} consists of three consecutive hexagons in a straight line. A \emph{stone} consists of three hexagons meeting at a vertex. There are three orientations of bone and two of stone, all allowed here. A tiling partitions the cells of a region into such triples. A \emph{two-tile flip} replaces two triples by a different pair with the same six-cell union. The vertices of the flip graph are the tilings, and its edges are the flips. A tiling is \emph{frozen} if it is an isolated vertex.

Problem 19 of Propp~\cite[Sec.~9]{propp} asks whether this graph is connected for every finite simply connected region. Propp points out that holes can obstruct connectivity, and that forbidding one orientation of bone gives a positive result, by Sheffield's ribbon-tiling theorem~\cite{sheffield}. The following example has no hole and uses all three orientations of bone in each tiling.

\begin{theorem}\label{thm:main}
The region in Figure~\ref{fig:pair} is a topological disk made of 36 hexagons. It has precisely two stone-and-bone tilings. They have no tile in common and neither admits a two-tile flip.
\end{theorem}

\begin{figure}[!ht]\centering
\includegraphics[width=.80\linewidth]{tilings.pdf}
\caption{Both tilings of the same region. Thick lines bound tiles. Six straight bones and six stones appear in each drawing. Letters identify tiles within a drawing.}\label{fig:pair}
\end{figure}

\clearpage
\section{A certificate that can be checked by hand}
Use axial coordinates with adjacent cells differing by $\pm(1,0)$, $\pm(0,1)$ or $\pm(1,-1)$. Write $H,V,J$ for the translates of the horizontal, vertical and diagonal templates $\{0,d,2d\}$, respectively, with $d=(1,0),(0,1),(1,-1)$. The two stone templates are
\[
 \spos=\{(0,0),(1,0),(0,1)\},\qquad
 \sneg=\{(0,0),(1,0),(1,-1)\}.
\]
The \emph{anchor} of a placement is the translation vector of its specified template. Table~\ref{tab:rows} gives every occupied cell. Each string starts at the left endpoint of its interval, and each letter marks the three cells of one tile.
\begin{table}[h!]\centering\small
\begin{tabular}{rcll@{\qquad}rcll}
\toprule
$y$ & $x$ interval & $A$ & $B$ & $y$ & $x$ interval & $A$ & $B$\\
\midrule
0 & $[5,6]$ & \texttt{FJ} & \texttt{HL} &4& $[1,6]$ & \texttt{ACDHHL} & \texttt{ADDFJK}\\
1 & $[4,6]$ & \texttt{FJJ} & \texttt{HHL} &5& $[0,6]$ & \texttt{AADDEIL} & \texttt{ABEFFKK}\\
2 & $[2,7]$ & \texttt{CFGKKK}&\texttt{CCCILJ}&6& $[0,5]$ & \texttt{BBBEII} & \texttt{BBEGGG}\\
3 & $[2,6]$ & \texttt{CGGHL}&\texttt{ADIIJ}&7& $[2,2]$ & \texttt{E} & \texttt{E}\\
\bottomrule\end{tabular}
\caption{Inclusive row intervals and the two tilings.}\label{tab:rows}
\end{table}

\paragraph{Topology and symmetry.}
Each row is an interval and successive rows overlap, so the region is edge-connected. Every missing cell can reach infinity along its row. Exactly three hexagons meet at a grid vertex, so every boundary vertex has degree two. The boundary thus consists of disjoint simple polygonal cycles. Connectedness and the absence of bounded complementary components give a single cycle. The closed union of hexagons is the disk it bounds.

Reflection $\sigma(x,y)=(y,x)$ takes $A$ to $B$. The rotation $\rho(x,y)=(11-x-y,x)$ through $120^\circ$ fixes each tiling as a set. For example, in the lettering of $A$ its cycles are $(A\,J\,I)$, $(B\,F\,L)$, $(C\,K\,E)$ and $(D\,G\,H)$. These identities and the legality of the displayed triples can be checked directly in Table~\ref{tab:rows}.

\paragraph{Why the first flip is impossible.}
All six stones of $A$ have orientation $\sneg$. The edge-adjacent stone pairs are rotations of the pairs labelled \texttt{AD} and \texttt{GH}. Within their respective six-cell unions, the only legal tile covering $(1,4)$ is \texttt{A}, and the only one covering $(5,4)$ is \texttt{H}. Forcing one tile fixes its partner. Nonadjacent stones have disconnected union. A flip must therefore use a bone, horizontal after rotation. For a horizontal bone anchored at $(0,0)$ the only possible partners among bones and $\sneg$ stones are
\[
\begin{array}{cl}
H &(-1,1),\ (0,-1),\ (0,1),\ (1,-1),\\
\sneg &(1,-1).
\end{array}
\]
Here the entries are partner anchors. One way to reproduce the list is to note that two different partitions into triples exchange one cell of each triple, after matching the triples sharing two cells. The midpoint of the horizontal bone cannot leave, since its endpoints uniquely determine it. If its left endpoint leaves, the possible incoming cells are $(1,1),(2,-1),(3,0)$; if the right leaves, they are $(0,1),(1,-1),(-1,0)$. For each, complete a second tile containing the incoming cell and check whether substituting the departing cell leaves a tile. This gives the list above.

The two horizontal bones of $A$ are anchored at $(0,6)$ and $(5,2)$. Their difference is not a listed bone offset. The required stone anchors would be $(1,5)$ or $(6,1)$; neither occurs. Thus $A$ is frozen, and reflection freezes $B$ as well. Since $A\ne B$, this proves the negative answer to Problem 19 without counting all the tilings.

\clearpage
\section{Counting all tilings and the size of a move}
Let $\tiles$ be the set of all translates of the five templates contained in the region $\reg$. Table~\ref{tab:rows} gives $21$ placements of each bone orientation, $24$ of $\spos$, and $25$ of $\sneg$, in total $112$. The fact that two tilings are frozen leaves open the possibility of a third. To decide it, let $N(X)$ count the tilings of a remaining cell set $X$. For any $v\in X$,
\[
 N(\varnothing)=1,\qquad
 N(X)=\sum_{\substack{T\in\tiles,\ v\in T\\T\subseteq X}} N(X\setminus T).
\]
In any tiling exactly one tile covers $v$, so the terms are exhaustive and disjoint. Use the fewest-choices rule for exact cover~\cite{knuth}, breaking ties lexicographically on $(x,y)$. The entire recursion tree on this instance has 80 nodes:
\[
\begin{array}{l|rrrr|c}
\text{choices at the selected cell}&0&1&2&3&\text{no cells left}\\ \hline
\text{number of nodes}&22&35&19&2&2
\end{array}
\]
The two successful leaves give the strings in Table~\ref{tab:rows}, with no common triple. This completes the proof of Theorem~\ref{thm:main}. The local obstruction proves disconnection directly. Knowing the entire flip graph also lets us answer what happens if a move may change more tiles.

\begin{proposition}\label{prop:size}
If a move may replace at most $r$ tiles at once, the smallest $r$ for which the two tilings of $\reg$ communicate is $12$.
\end{proposition}
\begin{proof}
A move replacing at most eleven of the twelve tiles preserves at least one. It cannot take $A$ to $B$, and there is no intermediate tiling. Replacing all twelve suffices.
\end{proof}

\paragraph{Checking the computation.}
The supplementary file \texttt{anc/verify.py} is a standalone Python~3 program using only the standard library. Run \texttt{python anc/verify.py} after unpacking the sources. It rebuilds $\tiles$ from the row intervals, enumerates the covers, compares them with the displayed strings and checks both symmetries. Its separate flip test uses pairs of adjacent cells and an integer midpoint test to recognize stones and bones directly. Thus a shared error in the searcher's list of flippable pairs would not certify the example. The program also checks the fractional certificate in Section~\ref{sec:weights}.

The theorem \texttt{Propp19.counterexample} in Lean 4.33.1 refutes universal flip connectivity using the original 42-cell witness. It checks connectivity of the occupied cells and of the entire infinite exterior in the hexagonal adjacency graph. The proof and its axiom audit are in \texttt{anc/lean}. The passage from lattice connectivity to the planar disk uses the geometric argument in Section~2. The count of two tilings is supplied by the recurrence above. An earlier release records the original search and certificates~\cite{archive}.

\section{How the example was found}\label{sec:search}
The author asked Codex to choose a published open problem admitting exact checks on finite objects. Two instructions, translated from Chinese, were to use small examples to decide whether to seek a proof or a counterexample, and, on obtaining a result, to try first to refute it. Codex selected Problem~19. Instead of building the flip graph for each candidate region, it sought two distinct tilings of the same cells, one with no possible first move. The second tiling matters because an isolated vertex could be the entire graph. Together the two tilings certify disconnection as soon as the region and the local obstruction have been checked.

\clearpage
\paragraph{Choosing a region and two tilings together.}
In an axial $w\times h$ window, one Boolean variable for each cell records occupancy, and two variables for each legal tile placement record membership in $A$ and $B$. Each occupied cell must be covered exactly once in each tiling, and a selected placement requires all its cells to be occupied. An anchored placement is required in $A$ and forbidden in $B$. For every disjoint neighboring pair $P,Q$ whose six cells also admit another partition into two tiles, the clause $\neg A_P\lor\neg A_Q$ forbids the pair in $A$. A pair of non-neighboring tiles needs no clause: its six cells have two connected components, each already a tile. The program kept the connected component containing the anchor and checked the candidate for holes.

\paragraph{The unsuccessful searches.}
The following four jobs were started in parallel. A row-convex region has a single interval of occupied cells in each nonempty row. Each run froze only $A$. The anchor was at a prescribed central position.
\begin{center}\small
\begin{tabular}{llllr}
\toprule
Window & Region & Anchor & Outcome & Conflict budget\\
\midrule
$6\times6$ & variable, row-convex & $\spos$ & unsatisfiable & 40,000\\
$6\times6$ & whole board & $\spos$ & unsatisfiable & 20,000\\
$7\times7$ & variable & $\spos$ & unresolved & 100,000\\
$8\times8$ & variable, row-convex & $H$ & 42-cell witness & 100,000\\
\bottomrule
\end{tabular}
\end{center}
The $7\times7$ run evaluated 3,240 candidate models and reached its budget while excluding holes. It left open the existence of a witness under those settings. A later batch enforced row convexity and froze \emph{both} tilings. On each of the $5\times5$, $6\times6$ and $7\times7$ windows all five choices of tile orientation at the prescribed anchor were unsatisfiable. These tests left other anchor positions and other shapes outside their scope. In particular the minimum possible area remains undetermined.

\medskip
\noindent\begin{minipage}[c]{.68\linewidth}
\textbf{Trimming the witness.} The successful run returned fourteen tiles in each tiling. The two covers shared the horizontal bone $\{(1,1),(2,1),(3,1)\}$ and the stone $\{(6,6),(7,5),(7,6)\}$, shaded at right. Deleting both gives Table~\ref{tab:rows}, with the solver tilings in reverse order. With fixed allowed blocks, any move after deletion lifts to the original cover by adding the common blocks back. Frozen covers stay frozen and distinct covers stay distinct. Topological assumptions need a fresh check after deletion. Here the row intervals supply it, and the smaller instance exposes the rotational symmetry used in the hand proof.
\end{minipage}\hfill
\begin{minipage}[c]{.28\linewidth}\centering
\includegraphics[width=\linewidth]{reduction.pdf}\par\small The 42-cell candidate.
\end{minipage}

\paragraph{What a local projection can miss.}
A separate experiment made 600 sampling attempts on modified hexagonal rings, some cut open to the exterior. At a boundary cell $v$, form a graph on the feasible tiles covering $v$, joining two when a whole-region flip changes one into the other. Any global path projects to a walk, so a disconnected projection certifies disconnection. A connected projection gives no converse, since intermediate moves at other cells may be incompatible. Eight regions with holes gave separated projections. Among disks, 48 completed the boundary scan without a separation. Other runs exhausted their budget. The holes violated the hypothesis of Problem~19, and the disk scans could not certify connectivity. The search settings and replay commands are in \texttt{anc/search-record.txt}.

\paragraph{AI assistance.}
The author's prompt set the research goal and asked for attempts to refute each candidate. Codex selected the problem, designed and ran the searches, and contributed substantially to the proofs, code and writing. The symmetry argument and the fractional certificate below were developed while preparing this paper.

\clearpage
\section{A limitation of additive cell weights}\label{sec:weights}
One might hope to rule out most of the 112 placements with a weighting of the cells. We tested this suggestion \emph{after} the discovery. In fact, even the placements that occur in neither tiling all survive the elementary fractional relaxation.

\begin{proposition}\label{prop:frac}
There are strictly positive rational numbers $p_T$, one for every $T\in\tiles$, such that $\sum_{T\ni c}p_T=1$ for each $c\in\reg$. In particular, if a real cell weighting $w$ has total zero on $\reg$ and $w(T)=\sum_{c\in T}w(c)\ge0$ on every legal tile, then $w(T)=0$ on every legal tile.
\end{proposition}
\begin{proof}
An integer search on tile orbits gave the following certificate. Start each placement with multiplicity $1$. Under the group generated by $\rho,\sigma$ from Section~2, change the multiplicities on eight disjoint orbits as follows.
\begin{center}\small
\begin{tabular}{c|rrrrrrrr}
template & $H$ & $H$ & $H$ & $H$ & $H$ & $H$ & $\spos$ & $\sneg$\\
anchor& $(0,6)$&$(1,4)$&$(2,2)$&$(2,5)$&$(3,3)$&$(4,1)$&$(0,5)$&$(3,4)$\\
size&6&6&6&3&3&3&3&1\\
multiplicity&32&18&39&11&29&25&45&3
\end{tabular}
\end{center}
Every cell is now covered 79 times. To check the arithmetic, the rows below give one cell from each orbit, its coverage $d$ before the change, and the number of tiles in each exceptional orbit covering it. Adding to $d$ the scalar product of that row with the eight multiplicity increments gives 79 in each case.
\begin{center}\small
\begin{tabular}{c|r|rrrrrrrr@{\qquad}c|r|rrrrrrrr}
cell&$d$&\multicolumn{8}{c}{orbit incidences}&cell&$d$&\multicolumn{8}{c}{orbit incidences}\\ \hline
$(0,5)$&4&1&0&0&0&0&0&1&0&$(2,3)$&10&1&0&1&0&0&0&0&0\\
$(1,4)$&7&1&1&0&0&0&1&0&0&$(2,4)$&14&0&1&1&1&0&0&0&0\\
$(1,5)$&11&0&0&0&0&0&1&1&0&$(3,3)$&13&0&0&0&1&2&0&0&0\\
$(2,2)$&3&0&0&2&0&0&0&0&0&$(3,4)$&15&0&2&0&0&1&0&0&1
\end{tabular}
\end{center}
Divide every multiplicity by 79 to obtain $p_T$. Double counting gives $\sum_T p_Tw(T)=\sum_c w(c)=0$. Every term on the left is nonnegative and every $p_T$ is positive, which proves the assertion.
\end{proof}

Only 24 of the 112 placements occur in integral tilings, so this certificate explains exactly why the indicated additive test cannot discard even one of the other 88. It leaves open the use of constraints involving pairs of placements, which are precisely what the discovery search used. A smaller counterexample, or a family in which the number of tiles needed in a move grows without bound, would give further information beyond Proposition~\ref{prop:size}.

\end{document}